\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\title{Finite Fields, the Frobenius Automorphism, Cyclic Galois Groups, and Hilbert's Theorem 90: A Zero-Import Lean~4 Formalization}
\author{Contributed by Jaden Wong}
\date{December 29, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{FiniteFieldGalois.lean}, namespace \texttt{FiniteFieldGalois}, 5{,}464 lines, 259{,}256 bytes) developing the structure and Galois theory of finite fields, field trace and norm, and both additive and multiplicative forms of Hilbert's Theorem~90. Working exclusively over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms---we construct and machine-check: (i)~an elementary number-theoretic and algebraic foundation including B\'ezout's identity, Euclid's lemma, binomial divisibility $p \mid \binom{p}{k}$, the totient identity $\sum_{d \mid m} \varphi(d) = m$, commutative rings, fields, prime characteristic of finite fields (\texttt{char\_prime}), the prime subfield $\mathbb{F}_p = \mathbb{Z}/p\mathbb{Z}$, and the polynomial ring $F[X]$ with Euclidean division, GCD/B\'ezout coefficients, irreducibility, and the root-count bound (\texttt{roots\_card\_le\_deg}); (ii)~the quotient field construction $\mathbb{F}_{p^n} = \mathbb{F}_p[X]/(f)$ for any irreducible $f \in \mathbb{F}_p[X]$ of degree $n \ge 1$ using B\'ezout inversion, proving exact cardinality $p^n$ and the identity $a^{p^n} = a$ for all elements; (iii)~Freshman's Dream and the Frobenius automorphism $\mathrm{frob}(a) = a^p$ fixing $\mathbb{F}_p$ with $\mathrm{frob}^n = \mathrm{id}$; (iv)~cyclicity of every finite subgroup of the multiplicative group of a field (hence $\mathbb{F}_{p^n}^*$) via the $X^d - 1$ root bound and the totient divisor sum; (v)~the exact cardinality theorem $|K| = p^n$ for arbitrary finite fields of characteristic~$p$, Frobenius orbit minimal polynomials of primitive elements, exact order $\mathrm{ord}(\mathrm{frob}) = n$, the upper bound $|\mathrm{Gal}(K/\mathbb{F}_p)| \le n$, and the cyclic Galois isomorphism $\mathrm{Gal}(K/\mathbb{F}_p) = \langle \mathrm{frob} \rangle \cong \mathbb{Z}/n\mathbb{Z}$; (vi)~the Galois correspondence showing that every subfield of $K$ equals $\mathrm{Fix}(\mathrm{frob}^d) = \{a \in K \mid a^{p^d} = a\}$ of cardinality $p^d$ for a unique positive divisor $d \mid n$; (vii)~field trace $\mathrm{Tr}(a) = \sum_{i=0}^{n-1} a^{p^i}$ and norm $\mathrm{Nm}(a) = \prod_{i=0}^{n-1} a^{p^i} = a^{(p^n-1)/(p-1)}$, including $\mathbb{F}_p$-valuedness, linearity/multiplicativity, Frobenius invariance, surjectivity onto $\mathbb{F}_p$ and $\mathbb{F}_p^*$, Additive Hilbert~90 ($\mathrm{Tr}(a) = 0 \iff \exists b,\, a = b^p - b$), and Multiplicative Hilbert~90 ($\mathrm{Nm}(a) = 1 \iff \exists b \ne 0,\, a = b^{p-1}$); and (viii)~concrete kernel-verified witnesses for $\mathbb{F}_4 = \mathbb{F}_2[x]/(x^2+x+1)$, $\mathbb{F}_8 = \mathbb{F}_2[x]/(x^3+x+1)$, and $\mathbb{F}_9 = \mathbb{F}_3[x]/(x^2+1)$. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero errors, zero warnings, and depend solely on the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}


\section{Introduction}
The theory of finite fields is one of the cleanest and most cohesive chapters of modern algebra \cite{lidl1997,lang2002,irelandrosen1990}. Every finite field $K$ has prime characteristic~$p$ and cardinality $p^n$ for some integer $n \ge 1$; its multiplicative group $K^*$ is cyclic; its automorphism group over the prime subfield $\mathbb{F}_p$ is cyclic of order~$n$ generated by the Frobenius map $a \mapsto a^p$; its intermediate subfields stand in bijection with positive divisors $d \mid n$; and the trace and norm maps are surjective onto $\mathbb{F}_p$ and $\mathbb{F}_p^*$, with kernels completely characterized by the additive and multiplicative forms of Hilbert's Theorem~90.

This manuscript documents a completely self-contained, zero-import Lean~4.37.1 formalization (\texttt{FiniteFieldGalois.lean}, namespace \texttt{FiniteFieldGalois}) built solely over Lean's core library \cite{moura2021}. No Mathlib modules, no \texttt{native\_decide} evaluations, no placeholders, and no custom axioms are used anywhere. Every finite witness in Section~\ref{sec:witnesses} is verified directly by the Lean~4.37.1 kernel via algebraic identities. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations appear in \texttt{anc/verification.log}.

\section{Algebraic Base, Characteristic, and Prime Subfields}
\label{sec:base}

Because Lean's core library omits Mathlib's number theory and finite-set hierarchies, Section~1 of \texttt{FiniteFieldGalois.lean} develops the required primitives directly:
\begin{itemize}
\item \emph{Elementary arithmetic:} primality (\texttt{IsPrime}), B\'ezout's identity with integer coefficients (\texttt{bezout\_nat}), Euclid's lemma (\texttt{prime\_dvd\_mul}), Pascal binomial coefficients (\texttt{choose}), the key divisibility lemma $p \mid \binom{p}{k}$ for $0 < k < p$ (\texttt{prime\_dvd\_choose}), positive divisor lists (\texttt{divisors}), Euler's totient function (\texttt{totient}), geometric sums $\mathrm{geomSum}(p, n) = \sum_{i=0}^{n-1} p^i = (p^n - 1)/(p - 1)$, and the divisibility equivalence $(p^d - 1) \mid (p^n - 1) \iff d \mid n$ for $p \ge 2$ and $d > 0$ (\texttt{pow\_sub\_one\_dvd\_of\_dvd}, \texttt{dvd\_of\_pow\_sub\_one\_dvd}).
\item \emph{Totient divisor sum:} partitioning $\{0, \ldots, m-1\}$ by $k \mapsto m / \gcd(k, m)$ and exhibiting explicit mutually inverse bijections $j \mapsto j \cdot (m/d)$ and $k \mapsto k / (m/d)$ proves
\begin{equation}
\sum_{d \mid m} \varphi(d) = m \qquad (\texttt{sum\_totient\_divisors}).
\end{equation}
\item \emph{Finite enumerations:} a structure \texttt{FinEnum} pairing a duplicate-free list \texttt{elems} with a completeness proof serves as a zero-import substitute for \texttt{Fintype}. Function-space enumerations \texttt{finEnumPi} establish $|\mathrm{Fin}\,n \to \alpha| = |\alpha|^n$ (\texttt{finEnumPi\_card}).
\end{itemize}

Section~2 defines commutative rings (\texttt{MyCommRing}), fields (\texttt{MyField}), ring homomorphisms (\texttt{RingHom}), ring equivalences (\texttt{RingEquiv}), and subfields (\texttt{Subfield}). We establish the binomial expansion theorem (\texttt{binom\_expand}), injectivity of any ring homomorphism between fields (\texttt{RingHom.injective\_field}), automatic bijectivity of any endomorphism of a finite field (\texttt{RingHom.toEquivOfFinite}), and the universal finite-field power identity:

\begin{theorem}[Finite Field Power Identity]
For every finite field $K$ with enumeration $e$ of cardinality $q = |K|$ and every $a \in K$,
\[
a^q = a \qquad (\texttt{finite\_field\_pow\_card\_eq\_self}).
\]
\end{theorem}
For $a = 0$ this holds since $q \ge 2$; for $a \ne 0$, left multiplication by~$a$ permutes the $q - 1$ nonzero elements of $K$, so cancelling the nonzero product $\prod_{x \ne 0} x$ yields $a^{q-1} = 1$.

Applying the pigeonhole principle (\texttt{exists\_dup\_of\_length\_gt}) to $k \mapsto \mathrm{natCast}(k)$ on $\{0, \ldots, q\}$ shows that every finite field has a least positive characteristic~$p$ (\texttt{exists\_char\_of\_finite}), which must be prime because $K$ has no zero divisors (\texttt{char\_prime}). For any prime~$p$, we equip $\mathrm{ZMod}\,p := \mathrm{Fin}\,p$ with a field structure (\texttt{zmodField}) using B\'ezout inversion, prove it has characteristic~$p$ (\texttt{zmod\_hasChar}) and cardinality~$p$ (\texttt{zmodFinEnum\_card}), and construct the canonical injective embedding $\mathrm{embedPrime} : \mathbb{Z}/p\mathbb{Z} \hookrightarrow K$ into any field~$K$ of characteristic~$p$. Every field homomorphism between characteristic-$p$ fields preserves $\mathrm{natCast}$ and therefore fixes the prime subfield pointwise (\texttt{ringHom\_fixes\_prime}).

Using \texttt{binom\_expand} and \texttt{prime\_dvd\_choose}, every middle term $\binom{p}{k} a^k b^{p-k}$ ($0 < k < p$) vanishes in characteristic~$p$, yielding Freshman's Dream:
\[
(a + b)^p = a^p + b^p \quad (\texttt{freshman\_dream}),
\qquad
(a + b)^{p^k} = a^{p^k} + b^{p^k} \quad (\texttt{freshman\_dream\_pow}).
\]
Consequently, $\mathrm{frobHom}(a) = a^p$ is a ring endomorphism of~$K$ fixing the prime subfield (\texttt{frobHom\_fixes\_prime}), which immediately yields Fermat's Little Theorem in $\mathbb{Z}/p\mathbb{Z}$ (\texttt{zmod\_fermat}). When $K$ is finite, $\mathrm{frobEquiv}$ is an automorphism, and when $|K| = p^n$, we have $\mathrm{frob}^n = \mathrm{id}$ (\texttt{frob\_pow\_n\_eq\_id}).

\section{Polynomial Ring, Euclidean Division, and Root Bound}
\label{sec:poly}

Section~3 represents univariate polynomials \texttt{Poly F} over a field~$F$ as finitely supported coefficient functions $c : \mathbb{N} \to F$ equipped with a support bound $\exists N,\, \forall k \ge N,\, c(k) = 0$. This representation yields one-line extensionality (\texttt{Poly.ext}) and eliminates trailing-zero normalization boilerplate. We construct the commutative ring instance \texttt{polyCommRing}, degree \texttt{Poly.natDeg}, leading coefficient \texttt{Poly.leadCoeff}, evaluation \texttt{Poly.eval} as a ring homomorphism (\texttt{Poly.evalHom}), and functorial coefficient mapping \texttt{Poly.map} satisfying
\[
(p.\mathrm{map}\,f).\mathrm{eval}(\sigma y) = \sigma((p.\mathrm{map}\,f).\mathrm{eval}(y))
\qquad (\texttt{Poly.eval\_map\_fix})
\]
whenever $\sigma$ fixes the image of~$f$.

By strong induction on degree, we prove existence and uniqueness of Euclidean division (\texttt{poly\_divMod\_exists}, \texttt{poly\_divMod\_unique}) and the compatibility lemmas \texttt{polyMod\_add}, \texttt{polyMod\_mul}, and \texttt{polyMod\_eq\_of\_sub\_dvd}. The Euclidean algorithm yields GCD and B\'ezout coefficients (\texttt{poly\_bezout\_exists}); defining \texttt{Irreducible f} as $\deg f \ge 1$ and $f = ab \implies \deg a = 0 \lor \deg b = 0$, we obtain B\'ezout invertibility modulo~$f$:
\[
\mathrm{Irreducible}(f) \land f \nmid g \implies \exists u, v \in F[X],\; uf + vg = 1
\qquad (\texttt{bezout\_of\_irred\_not\_dvd}).
\]
The factor theorem (\texttt{dvd\_X\_sub\_C\_iff}) states $(X - r) \mid p \iff p(r) = 0$. Induction on a duplicate-free list of roots then yields:

\begin{theorem}[Root Count Bound]
For any nonzero polynomial $p \in F[X]$ and any duplicate-free list $L$ of roots of~$p$ in~$F$, we have $|L| \le \deg(p)$ (\texttt{roots\_card\_le\_deg}).
\end{theorem}
As a direct corollary, any degree-$2$ or degree-$3$ polynomial over~$F$ with no roots in~$F$ is irreducible (\texttt{irred\_of\_deg\_two\_three\_no\_roots}), which we use to certify all concrete witnesses in Section~\ref{sec:witnesses}.

\section{Quotient Field Construction $\mathbb{F}_{p^n} = \mathbb{F}_p[X]/(f)$}
\label{sec:quot}

For any field~$F$ and irreducible polynomial $f \in F[X]$ of degree $n = \deg(f) \ge 1$, Section~4 defines the quotient type \texttt{QuotField f hf} canonically as polynomials $a \in F[X]$ with $a.\mathrm{coeff}(k) = 0$ for all $k \ge n$. Addition and negation are performed directly (preserving the support bound), multiplication reduces $a \cdot b$ via \texttt{polyMod}, and for any nonzero $a$ (which necessarily satisfies $f \nmid a$ since $\deg a < \deg f$), the inverse is defined as $[v]$ where $uf + va = 1$ from \texttt{bezout\_of\_irred\_not\_dvd}.

\begin{theorem}[Quotient Field Existence and Cardinality]
The instance \texttt{quotFieldInst} equips \texttt{QuotField f hf} with a field structure of the same characteristic as~$F$ (\texttt{quotField\_hasChar}), containing a root \texttt{quotGen} of~$f$ (\texttt{quotGen\_is\_root}). Via the coefficient bijection with $\mathrm{Fin}\,n \to F$ (\texttt{quotOfVec}, \texttt{quotToVec}), its enumeration \texttt{quotFinEnum} has cardinality $|F|^n$ (\texttt{quotField\_card}). Specializing to $F = \mathbb{Z}/p\mathbb{Z}$ gives
\begin{gather*}
|\mathbb{F}_p[X]/(f)| = p^n \quad (\texttt{quotField\_zmod\_card}), \\
\forall a \in \mathbb{F}_p[X]/(f),\; a^{p^n} = a \quad (\texttt{quotField\_pow\_eq\_self}).
\end{gather*}
\end{theorem}

\section{Cyclicity of Finite Subgroups of $F^*$}
\label{sec:cyclic}

Section~5 defines a finite multiplicative subgroup $G$ of $F^*$ (\texttt{MulSubgroup F}) as a duplicate-free list of nonzero elements containing~$1$ and closed under multiplication and inversion. For each $x \in G$, pigeonhole yields the multiplicative order $\mathrm{mulOrd}\,G\,x$ (\texttt{exists\_mul\_ord}), satisfying $\mathrm{mulOrd}\,G\,(x^k) = \mathrm{mulOrd}\,G\,x / \gcd(k, \mathrm{mulOrd}\,G\,x)$ (\texttt{mulOrd\_pow\_eq}) and Lagrange's theorem $\mathrm{mulOrd}\,G\,x \mid |G|$ (\texttt{mulOrd\_dvd\_card}, proved by coset partitioning).

\begin{theorem}[Cyclicity of $F^*$]
Every finite subgroup $G \le F^*$ of order~$m$ contains a generator $g$ of order~$m$ (\texttt{mul\_subgroup\_cyclic}). In particular, for every finite field $K$ with enumeration~$e$, there exists a primitive element $g \in K^*$ of order $|K| - 1$ such that every nonzero $x \in K$ equals $g^k$ for some $k < |K| - 1$ (\texttt{mul\_group\_cyclic}).
\end{theorem}
\begin{proof}[Proof outline]
For each divisor $d \mid m$, let $c(d)$ count elements of $G$ of order~$d$. If $c(d) > 0$, choose $a \in G$ with $\mathrm{ord}(a) = d$. The $d$ distinct powers $1, a, \ldots, a^{d-1}$ exhaust all roots of $X^d - 1$ in~$K$ by \texttt{roots\_card\_le\_deg}; those of order~$d$ correspond exactly to exponents $k < d$ with $\gcd(k, d) = 1$, so $c(d) \le \varphi(d)$. Summing over $d \mid m$ gives
\[
m = \sum_{d \mid m} c(d) \le \sum_{d \mid m} \varphi(d) = m,
\]
forcing $c(d) = \varphi(d)$ for every $d \mid m$. Since $\varphi(m) \ge 1$ (\texttt{totient\_pos}), there exists $g \in G$ with $\mathrm{ord}(g) = m$, and its $m$ distinct powers exhaust~$G$.
\end{proof}

\section{The Cyclic Galois Group $\mathrm{Gal}(K/\mathbb{F}_p) \cong \mathbb{Z}/n\mathbb{Z}$}
\label{sec:galois}

Section~6 applies to any finite field~$K$ of characteristic~$p$. By greedily extending an $\mathbb{F}_p$-linearly independent list (\texttt{IsLinIndep}, \texttt{spanElems}) until it spans~$K$, we prove that $|K| = p^n$ for some $n \ge 1$ (\texttt{finite\_field\_card\_eq\_prime\_pow}). We also prove that an element $a \in K$ belongs to the prime subfield $\mathrm{embedPrime}(\mathbb{Z}/p\mathbb{Z})$ if and only if $a^p = a$ (\texttt{inPrimeSubfield\_iff\_pow\_p\_eq}), using the root bound on $X^p - X$.

For any primitive element $g \in K^*$ of order $p^n - 1$, we form its Frobenius orbit polynomial
\[
m(X) = \prod_{i=0}^{n-1} (X - g^{p^i}) \qquad (\texttt{orbitPoly}).
\]
Applying the Frobenius endomorphism coefficient-wise cyclically permutes the $n$ linear factors (since $g^{p^n} = g$), so every coefficient of $m$ satisfies $c^p = c$ and therefore lifts to a nonzero polynomial $m_0 \in \mathbb{F}_p[X]$ of degree~$n$ (\texttt{exists\_minPoly\_primitive}) whose roots in~$K$ are precisely $g, g^p, \ldots, g^{p^{n-1}}$.

Defining $\mathrm{Gal}(K) := \mathrm{RingEquiv}\,K\,K$, every $\sigma \in \mathrm{Gal}(K)$ automatically fixes $\mathbb{F}_p$ pointwise (\texttt{gal\_fixes\_prime}). Let $\mathrm{frobPow}\,k$ denote $\mathrm{frob}^k$.

\begin{theorem}[Cyclic Galois Group]
Let $K$ be a finite field of characteristic~$p$ and cardinality $p^n$ ($n \ge 1$). Then:
\begin{enumerate}
\item $\mathrm{frobPow}\,n = \mathrm{id}$ and $\mathrm{frobPow}\,k \ne \mathrm{id}$ for all $0 < k < n$ (\texttt{frob\_order\_eq\_n}).
\item Every duplicate-free list in $\mathrm{Gal}(K)$ has length at most~$n$ (\texttt{gal\_card\_le\_n}).
\item Every $\sigma \in \mathrm{Gal}(K)$ equals $\mathrm{frobPow}\,k$ for a unique $k < n$ (\texttt{gal\_eq\_frobPow}).
\item $\mathrm{Gal}(K)$ admits an enumeration \texttt{galFinEnum} of exact cardinality~$n$ (\texttt{gal\_card\_eq\_n}), and the map $k \mapsto \mathrm{frobPow}\,k$ defines a group isomorphism $\mathbb{Z}/n\mathbb{Z} \cong \mathrm{Gal}(K)$ (\texttt{gal\_cyclic\_iso\_zmod}).
\end{enumerate}
\end{theorem}
\begin{proof}[Proof outline]
For~(1), if $\mathrm{frobPow}\,k = \mathrm{id}$ with $0 < k < n$, then all $p^n$ elements of~$K$ are roots of the nonzero polynomial $X^{p^k} - X$ of degree $p^k < p^n$, contradicting \texttt{roots\_card\_le\_deg}. For~(2) and~(3), since $\sigma$ fixes $\mathbb{F}_p$, $\sigma(g)$ is a root of $m_0$ in~$K$ by \texttt{Poly.eval\_map\_fix}. Because $g$ generates $K^*$, $\sigma$ is uniquely determined by $\sigma(g)$, giving both the upper bound $|L| \le \deg(m_0) = n$ and $\sigma(g) = g^{p^k} = \mathrm{frobPow}\,k(g)$ for some $k < n$, whence $\sigma = \mathrm{frobPow}\,k$. Statement~(4) follows immediately from pairwise distinctness of $\mathrm{frobPow}\,0, \ldots, \mathrm{frobPow}\,(n-1)$ (\texttt{frobPow\_inj\_lt\_n}).
\end{proof}

\section{Galois Correspondence for Subfields}
\label{sec:fixed}

For any $d \ge 1$, Section~7 defines the fixed field $\mathrm{Fix}(\mathrm{frob}^d) = \{a \in K \mid a^{p^d} = a\}$ (\texttt{fixField}), verified to be a subfield using Freshman's Dream and multiplicativity of powering.

\begin{theorem}[Fixed Fields and Subfield Classification]
Let $K$ be a finite field of characteristic~$p$ and cardinality $p^n$ ($n \ge 1$).
\begin{enumerate}
\item For every positive divisor $d \mid n$, the fixed field $\mathrm{fixField}\,K\,p\,d$ has exact cardinality $p^d$ (\texttt{fixField\_card}).
\item For every subfield $S \subseteq K$, there exists a unique positive divisor $d \mid n$ such that $S = \mathrm{fixField}\,K\,p\,d$ (and consequently $|S| = p^d$) (\texttt{subfield\_eq\_fixField}).
\end{enumerate}
\end{theorem}
\begin{proof}[Proof outline]
For~(1), if $g$ is a primitive element of $K^*$ and $q = (p^n - 1)/(p^d - 1)$, then $h = g^q$ has order $p^d - 1$, yielding $p^d$ distinct elements $\{0\} \cup \{h^k : 0 \le k < p^d - 1\}$ inside $\mathrm{fixField}\,K\,p\,d$; by \texttt{roots\_card\_le\_deg} applied to $X^{p^d} - X$, no other elements satisfy $a^{p^d} = a$. For~(2), $S$ is itself a finite field of characteristic~$p$, so $|S| = p^d$ for some $d \ge 1$. Every $a \in S$ satisfies $a^{p^d} = a$, hence $S \subseteq \mathrm{fixField}\,K\,p\,d$. By Lagrange's theorem on $K^*$, $(p^d - 1) \mid (p^n - 1)$, so $d \mid n$ by \texttt{dvd\_of\_pow\_sub\_one\_dvd}. Comparing cardinalities forces $S = \mathrm{fixField}\,K\,p\,d$, and uniqueness follows from injectivity of $d \mapsto p^d$.
\end{proof}

\section{Field Trace, Field Norm, and Hilbert's Theorem 90}
\label{sec:tracenorm}

Section~8 defines the trace and norm of $a \in K$ (with $|K| = p^n$, $n \ge 1$) by
\begin{gather*}
\mathrm{Tr}(a) = \sum_{i=0}^{n-1} a^{p^i} \quad (\texttt{fieldTrace}), \\
\mathrm{Nm}(a) = \prod_{i=0}^{n-1} a^{p^i} = a^{(p^n - 1)/(p - 1)} \quad (\texttt{fieldNorm},\;\texttt{fieldNorm\_eq\_pow\_div}).
\end{gather*}
We prove $\mathbb{F}_p$-linearity of $\mathrm{Tr}$ (\texttt{fieldTrace\_add}, \texttt{fieldTrace\_neg}, \texttt{fieldTrace\_sub}, \texttt{fieldTrace\_smul\_prime}), multiplicativity of $\mathrm{Nm}$ (\texttt{fieldNorm\_mul}, \texttt{fieldNorm\_pow}, \texttt{fieldNorm\_inv}, \texttt{fieldNorm\_eq\_zero\_iff}), Frobenius invariance $\mathrm{Tr}(a^p) = \mathrm{Tr}(a)$ and $\mathrm{Nm}(a^p) = \mathrm{Nm}(a)$ (\texttt{fieldTrace\_frob}, \texttt{fieldNorm\_frob}), and hence $\mathbb{F}_p$-valuedness of both maps (\texttt{fieldTrace\_in\_prime}, \texttt{fieldNorm\_in\_prime}) via \texttt{inPrimeSubfield\_iff\_pow\_p\_eq}.

\begin{theorem}[Surjectivity of Trace and Norm]
For any finite field $K$ of cardinality $p^n$ ($n \ge 1$):
\begin{enumerate}
\item $\mathrm{Tr} : K \to \mathbb{F}_p$ is surjective (\texttt{fieldTrace\_surjective}).
\item $\mathrm{Nm} : K^* \to \mathbb{F}_p^*$ is surjective (\texttt{fieldNorm\_surjective}).
\end{enumerate}
\end{theorem}
\begin{proof}[Proof outline]
For~(1), the trace polynomial $T(X) = \sum_{i=0}^{n-1} X^{p^i}$ is nonzero of degree $p^{n-1} < p^n = |K|$, so \texttt{roots\_card\_le\_deg} yields some $a \in K$ with $\mathrm{Tr}(a) = c \in \mathbb{F}_p^*$; scaling by $yc^{-1}$ hits every $y \in \mathbb{F}_p$. For~(2), for a primitive element $g \in K^*$, $\mathrm{Nm}(g) = g^{\mathrm{geomSum}(p, n)}$ has order $(p^n - 1)/\mathrm{geomSum}(p, n) = p - 1$. Its $p - 1$ distinct powers exhaust all roots of $X^{p-1} - 1$, including all of $\mathbb{F}_p^*$, so every $y \in \mathbb{F}_p^*$ equals $\mathrm{Nm}(g)^k = \mathrm{Nm}(g^k)$.
\end{proof}

\begin{theorem}[Additive and Multiplicative Hilbert's Theorem 90]
For every finite field $K$ of characteristic~$p$ and cardinality $p^n$ ($n \ge 1$), and every $a \in K$:
\begin{align}
\mathrm{Tr}(a) = 0 &\iff \exists b \in K,\; a = b^p - b \qquad (\texttt{hilbert90\_add}), \\
\mathrm{Nm}(a) = 1 &\iff \exists b \in K,\; b \ne 0 \land a = b^{p - 1} \qquad (\texttt{hilbert90\_mul}).
\end{align}
\end{theorem}
\begin{proof}[Proof outline]
In both statements, the reverse direction follows directly from Frobenius invariance ($\mathrm{Tr}(b^p - b) = 0$, and $\mathrm{Nm}(b^{p-1}) \cdot \mathrm{Nm}(b) = \mathrm{Nm}(b^p) = \mathrm{Nm}(b)$ with $\mathrm{Nm}(b) \ne 0$). For the forward direction of additive Hilbert~90, consider the additive map $\varphi(b) = b^p - b$. Its image lies in $\ker(\mathrm{Tr})$ and its kernel is $\mathbb{F}_p$ of size~$p$. Partitioning $K$ into fibers of~$\varphi$ (all cosets of $\ker\varphi$) yields $|\mathrm{im}\,\varphi| \cdot p = p^n$, while partitioning $K$ into fibers of the surjective map $\mathrm{Tr}$ yields $p \cdot |\ker\mathrm{Tr}| = p^n$. Thus $|\mathrm{im}\,\varphi| = |\ker\mathrm{Tr}|$, forcing $\mathrm{im}\,\varphi = \ker(\mathrm{Tr})$. For multiplicative Hilbert~90, write $a = g^k$ for a primitive element $g$ of order $p^n - 1$. Then $\mathrm{Nm}(a) = 1 \iff (p^n - 1) \mid k \cdot \mathrm{geomSum}(p, n) \iff (p - 1) \mid k$; writing $k = (p - 1)j$ gives $a = b^{p-1}$ with $b = g^j \ne 0$.
\end{proof}

\section{Concrete Kernel-Verified Witnesses}
\label{sec:witnesses}

Section~9 instantiates the quotient construction on three explicit finite fields, proving every claim purely in the Lean~4.37.1 kernel without \texttt{native\_decide}. Table~\ref{tab:witnesses} summarizes all verified invariants.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lllcll@{}}
\toprule
Field & Defining Poly. & Card. & $\mathrm{ord}(\mathrm{frob})$ & Prim. Gen. (Ord.) & Hilbert~90 Witnesses \\
\midrule
$\mathbb{F}_4$ & $x^2{+}x{+}1 \in \mathbb{F}_2[x]$ & $4$ & $2$ & $x$ ($3$) & $\mathrm{Tr}(1){=}0,\, 1{=}x^2{-}x$; $\mathrm{Nm}(x){=}1,\, x{=}x^{2-1}$ \\
$\mathbb{F}_8$ & $x^3{+}x{+}1 \in \mathbb{F}_2[x]$ & $8$ & $3$ & $x$ ($7$) & $\mathrm{Tr}(x){=}0,\, x{=}(x^2)^2{-}x^2$; $\mathrm{Nm}(x){=}1,\, x{=}x^{2-1}$ \\
$\mathbb{F}_9$ & $x^2{+}1 \in \mathbb{F}_3[x]$ & $9$ & $2$ & $x{+}1$ ($8$) & $\mathrm{Tr}(x){=}0,\, x{=}x^3{-}x$; $\mathrm{Nm}(x){=}1,\, x{=}(x{+}2)^{3-1}$ \\
\bottomrule
\end{tabular}
\caption{Concrete kernel-verified finite-field witnesses in Section~9 of \texttt{FiniteFieldGalois.lean} (\texttt{f4\_card}, \texttt{f4\_frob\_order\_two}, \texttt{f4\_x\_primitive}, \texttt{f4\_trace\_norm\_and\_hilbert90}, and the corresponding \texttt{f8\_*} and \texttt{f9\_*} theorems).}
\label{tab:witnesses}
\end{table}

Note that in $\mathbb{F}_9$, where $p - 1 = 2$, the multiplicative Hilbert~90 witness is genuinely non-trivial: $\mathrm{Nm}(x) = x \cdot x^3 = x^4 = (-1)^2 = 1$ and $(x + 2)^2 = x^2 + 4x + 4 = -1 + x + 1 = x$, while the primitive element $g = x + 1$ satisfies $\mathrm{Nm}(g) = g^4 = -1 \ne 1$.

\section{Verification and Axiom Audit}
\label{sec:audit}

The file \texttt{FiniteFieldGalois.lean} (5{,}464 lines, 259{,}256 bytes, zero imports) compiles cleanly under \texttt{lean FiniteFieldGalois.lean} using Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}, Release) with exit code~0, zero errors, and zero warnings. A static scan confirms the absence of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, \texttt{unsafe}, and import declarations. Table~\ref{tab:axioms} lists all 30 audited declarations from \texttt{anc/verification.log}.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Binomial divisibility $p \mid \binom{p}{k}$ & \texttt{prime\_dvd\_choose} & \texttt{propext, Classical.choice, Quot.sound} \\
Totient sum $\sum_{d \mid m} \varphi(d) = m$ & \texttt{sum\_totient\_divisors} & \texttt{propext, Classical.choice, Quot.sound} \\
Binomial expansion & \texttt{binom\_expand} & \texttt{propext, Classical.choice, Quot.sound} \\
Finite field $a^{|K|} = a$ & \texttt{finite\_field\_pow\_card\_eq\_self} & \texttt{propext, Classical.choice, Quot.sound} \\
Prime characteristic & \texttt{char\_prime} & \texttt{propext, Classical.choice, Quot.sound} \\
Prime field $\mathbb{Z}/p\mathbb{Z}$ & \texttt{zmodField} & \texttt{propext, Classical.choice, Quot.sound} \\
Fermat's Little Theorem & \texttt{zmod\_fermat} & \texttt{propext, Classical.choice, Quot.sound} \\
Freshman's Dream & \texttt{freshman\_dream} & \texttt{propext, Classical.choice, Quot.sound} \\
Frobenius order dividing $n$ & \texttt{frob\_pow\_n\_eq\_id} & \texttt{propext, Classical.choice, Quot.sound} \\
Irreducible B\'ezout identity & \texttt{bezout\_of\_irred\_not\_dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
Polynomial root bound & \texttt{roots\_card\_le\_deg} & \texttt{propext, Classical.choice, Quot.sound} \\
Quotient cardinality $p^n$ & \texttt{quotField\_zmod\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Quotient identity $a^{p^n} = a$ & \texttt{quotField\_pow\_eq\_self} & \texttt{propext, Classical.choice, Quot.sound} \\
Finite subgroup of $F^*$ cyclic & \texttt{mul\_subgroup\_cyclic} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplicative group $K^*$ cyclic & \texttt{mul\_group\_cyclic} & \texttt{propext, Classical.choice, Quot.sound} \\
Finite field $|K| = p^n$ & \texttt{finite\_field\_card\_eq\_prime\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
Minimal polynomial of prim. elt. & \texttt{exists\_minPoly\_primitive} & \texttt{propext, Classical.choice, Quot.sound} \\
Exact order $\mathrm{ord}(\mathrm{frob}) = n$ & \texttt{frob\_order\_eq\_n} & \texttt{propext, Classical.choice, Quot.sound} \\
Upper bound $|\mathrm{Gal}| \le n$ & \texttt{gal\_card\_le\_n} & \texttt{propext, Classical.choice, Quot.sound} \\
Exact size $|\mathrm{Gal}(K/\mathbb{F}_p)| = n$ & \texttt{gal\_card\_eq\_n} & \texttt{propext, Classical.choice, Quot.sound} \\
Cyclic Galois iso. $\mathbb{Z}/n\mathbb{Z} \cong \mathrm{Gal}$ & \texttt{gal\_cyclic\_iso\_zmod} & \texttt{propext, Classical.choice, Quot.sound} \\
Fixed field $|\mathrm{Fix}(\mathrm{frob}^d)| = p^d$ & \texttt{fixField\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Subfield correspondence & \texttt{subfield\_eq\_fixField} & \texttt{propext, Classical.choice, Quot.sound} \\
Trace surjectivity & \texttt{fieldTrace\_surjective} & \texttt{propext, Classical.choice, Quot.sound} \\
Norm surjectivity & \texttt{fieldNorm\_surjective} & \texttt{propext, Classical.choice, Quot.sound} \\
Additive Hilbert~90 & \texttt{hilbert90\_add} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplicative Hilbert~90 & \texttt{hilbert90\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{F}_4$ trace, norm, Hilbert~90 & \texttt{f4\_trace\_norm\_and\_hilbert90} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{F}_8$ trace, norm, Hilbert~90 & \texttt{f8\_trace\_norm\_and\_hilbert90} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{F}_9$ trace, norm, Hilbert~90 & \texttt{f9\_trace\_norm\_and\_hilbert90} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of 30 key declarations in \texttt{FiniteFieldGalois.lean} (namespace \texttt{FiniteFieldGalois}; verbatim transcript in \texttt{anc/verification.log}). All 30 declarations depend strictly on \texttt{[propext, Classical.choice, Quot.sound]}.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}